\documentclass[12pt]{article}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,mathtools,amsthm}
\usepackage[letterpaper,top=2cm,bottom=2cm,left=2.5cm,right=2cm]{geometry}
\usepackage[affil-it]{authblk}
\usepackage{enumitem,etoolbox}
\usepackage[
  backend=biber,style=alphabetic,sorting=nyt,maxnames=99,giveninits=true,
  doi=true,url=false,isbn=false,eprint=true
]{biblatex}
\AtBeginBibliography{\rightskip=0pt plus 1.5em\relax}
\usepackage[colorlinks=true,allcolors=blue]{hyperref}
\hypersetup{
  pdftitle={Global regularity for periodic De Gregorio flows with a degenerate zero of positive strain},
  pdfauthor={Zhenyu Sun},
  pdfsubject={Periodic De Gregorio equation and global regularity},
  pdfkeywords={De Gregorio equation, Hilbert transform, vortex stretching, 35Q35, 76B03, 35B65, 35B44, 42A50}
}
\allowdisplaybreaks[2]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\T}{\mathbb{T}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathcal{Q}}
\newcommand{\B}{\mathcal{B}}
\newcommand{\Pot}{\mathcal{R}}
\newcommand{\Zp}{\mathcal{Z}_+}

\DeclareMathOperator{\sgn}{sgn}
\DeclareMathOperator{\osc}{osc}
\DeclareMathOperator{\arccot}{arccot}
\DeclareMathOperator{\pv}{p.v.}
\DeclareMathOperator{\Argmax}{arg\,max}

\title{Global regularity for periodic De Gregorio flows\\
with a degenerate zero of positive strain}
\author{Zhenyu Sun}
\date{December 8, 2026}

\begin{document}
\maketitle

\begin{abstract}
We prove global smoothness for the periodic De Gregorio equation when the smooth mean-zero initial vorticity $\omega_0$ has exactly one zero $a_0$ of positive Hilbert strain and $\omega_0'(a_0)=0$. For data with just two zeros, both crossings, degeneracy at the negative crossing suffices for any separation between the zeros. The criterion also allows arbitrarily many sign changes and intervals of zeros. The characteristic from $a_0$ remains at the minimum of a primitive of $-\omega$. Relative to this minimum the primitive has two nonnegative tails, which give an exact dissipation identity for a moving critical moment. A pointwise flux estimate then controls the primitive oscillation and the strain on the distinguished characteristic, ruling out finite-time breakdown.
\end{abstract}

\begingroup
\small
\makeatletter
\patchcmd{\l@section}{1.0em}{0.42em}{}{}
\makeatother
\tableofcontents
\endgroup
\clearpage

\section{Introduction and main results}\label{sec:introduction}

On the circle $\T=\R/(2\pi\Z)$, the De Gregorio equation for the vorticity $\omega$ and velocity $u$ is
\begin{equation}\label{eq:DG}
 \partial_t\omega+u\partial_x\omega=(\partial_xu)\omega,
 \qquad \partial_xu=H\omega,\qquad \int_{\T}u\,dx=0.
\end{equation}
The condition on the mean fixes the additive constant in $u$. We use the periodic Hilbert transform with the convention
\begin{equation}\label{eq:H}
 H(e^{inx})=-i\sgn(n)e^{inx}\quad(n\in\Z),\qquad
 Hg(x)=\frac1{2\pi}\pv\int_{\T}g(y)\cot\frac{x-y}{2}\,dy,
\end{equation}
with $\sgn(0)=0$. We write
\begin{equation*}
 q=H\omega=u_x,\qquad \Lambda=H\partial_x=\partial_xH,
\end{equation*}
where $\Lambda$ has Fourier multiplier $|n|$. Integration on $\T$ uses Lebesgue measure $dx$.

De Gregorio introduced~\eqref{eq:DG} by adding transport to the Constantin--Lax--Majda model of vortex stretching~\cite{ConstantinLaxMajda1985,DeGregorio1990,DeGregorio1996}. Okamoto, Sakajo, and Wunsch studied the family obtained by varying the coefficient of the transport term~\cite{OkamotoSakajoWunsch2008}. On the real line, finite-time blowup occurs for H\"older data and even for smooth, compactly supported data~\cite{ElgindiJeong2020,ChenHouHuang2021}. On the circle, Chen constructed blowup solutions in $C^\alpha$ for every $0<\alpha<1$~\cite{Chen2025}. Global regularity for general smooth periodic data remains open.

In the absence of odd symmetry, the zeros may move, and the vorticity can change sign on either semicircle based at a zero. We impose a condition on the initial strain at the zeros. For real $w\in C^\infty(\T)$, write
\begin{equation}\label{eq:positivezero}
 \Zp(w)=\bigl\{x\in\T : w(x)=0,\ Hw(x)>0\bigr\}.
\end{equation}

\begin{theorem}[Global regularity]\label{thm:main}
Let $\omega_0\in C^\infty(\T)$ be real-valued with $\int_{\T}\omega_0\,dx=0$, and suppose that there exists $a_0\in\T$ such that
\begin{equation}\label{eq:mainhyp}
 \Zp(\omega_0)=\{a_0\},
 \qquad \omega_0'(a_0)=0.
\end{equation}
Then the periodic De Gregorio equation \eqref{eq:DG} admits a unique global smooth solution $\omega\in C^\infty([0,\infty)\times\T)$ with initial datum $\omega(0,\cdot)=\omega_0$.

Let $a(0)=a_0$ and $\dot a(t)=u(t,a(t))$. Write $\osc_{\T}g=\max_{\T}g-\min_{\T}g$ and set
\begin{align}
 q_a(t)&=H\omega(t,a(t)),&
 \B(t)&=\osc_{\T}\bigl(Hu(t,\cdot)\bigr),\label{eq:mainquantities}\\
 \Q(t)&=-\int_{-\pi}^{\pi}\sgn(x)\,
       \omega(t,a(t)+x)\cot^2\frac{x}{2}\,dx.\label{eq:mainQ}
\end{align}
For every $t\ge0$, the integral in \eqref{eq:mainQ} is absolutely convergent, $q_a(t)>0$, and the solution satisfies the quantitative bounds
\begin{equation}\label{eq:mainbounds}
 \begin{split}
 0<\Q(t)&\le \Q_0:=\Q(0),\\
 \B(t)+2\kappa q_a(t)&\le Z_0e^{\lambda t},\\
 q_a(t)^2&\le \frac{\Q_0Z_0}{2\pi^2}e^{\lambda t},
 \end{split}
\end{equation}
where the constants $\kappa$, $Z_0$, and $\lambda$ are given explicitly by
\begin{equation}\label{eq:constants}
 \kappa=\frac{4\log2-1}{3},\qquad
 Z_0=\B(0)+2\kappa H\omega_0(a_0),\qquad
 \lambda=\frac{\kappa\Q_0}{2\pi^2}.
\end{equation}
\end{theorem}

A negative crossing is an isolated zero at which the sign changes from positive to negative as $x$ increases. At a positive crossing the signs occur in reverse order. When the only zeros are two crossings, the sign of the strain at each follows from the extremum principle for the primitive.

\begin{corollary}[Two crossings]\label{cor:two}
Let $\omega_0\in C^\infty(\T)$ have zero mean, and suppose that $\{\omega_0=0\}$ consists of two sign-changing points. If the negative crossing $a_0$ satisfies $\omega_0'(a_0)=0$, then the corresponding solution of \eqref{eq:DG} is globally smooth for all $t\ge0$. The two zeros may have arbitrary angular separation, and no reflection or rotational symmetry is required.
\end{corollary}

The primitive $f=Hu$ satisfies $f_x=-\omega$. For the two-crossing data in Corollary~\ref{cor:two}, $f$ increases on one arc and decreases on the other. Since $\omega$ has mean zero, this gives
\begin{equation}\label{eq:two-mass}
 \B(t)=\tfrac12\|\omega(t)\|_{L^1(\T)}.
\end{equation}
With more sign changes, the oscillation is strictly smaller than half the total variation of the primitive. Indeed, both arcs between a minimum and a maximum would have to be monotone for equality to hold.

Jia, Stewart, and \v{S}ver\'ak proved stability results near the sinusoidal equilibria~\cite{JiaStewartSverak2019}. Lei, Liu, and Ren obtained global solutions for sign-definite vorticity under the condition $\sqrt{|\omega_0|}\in H^1$, and also studied perturbations of equilibria~\cite{LeiLiuRen2020}. For odd data of one sign on a half-period, Chen proved global regularity under weighted hypotheses and derived estimates from a cotangent-squared moment at a degenerate origin~\cite[Theorem~2 and \S2.3]{Chen2025}. In the same symmetry class, Hou, Qin, and Song treated the generalized equation under an endpoint bound and a sign condition on the strain at interior zeros~\cite[Theorem~4.1]{HouQinSong2026}. For the De Gregorio equation, their endpoint bound allows a simple crossing at the origin.

\subsection{The moving minimum and the critical moment}\label{subsec:overview}

Two facts about the strain $q=u_x$ explain the choice of characteristic. First, a global minimum of the nonconstant primitive $f$ has $\omega=0$ and $q=-\Lambda f>0$. Second, the positive pressure in the strain equation makes the inverse square root of the flow Jacobian convex in time. An initial zero with nonpositive strain therefore retains nonpositive strain. It follows that the characteristic $a(t)$ from~\eqref{eq:mainhyp} is the unique global minimum of $f$ throughout the smooth lifespan. The same convexity shows that, at any finite maximal time $T$, some fixed zero characteristic would have strain at least $2/(T-t)$ (Section~\ref{sec:zeros}).

In the frame of $a(t)$, write $\Omega(x)=f(a(t)+x)-f(a(t))$. It is nonnegative on both semicircles. At the minimum, $f''=0$ at time zero forces $f^{(3)}=0$, and transport preserves the resulting cubic vanishing of the vorticity. These facts make $\Q$ finite and positive. The weight in~\eqref{eq:mainQ} agrees, up to normalization, with the critical weight in the odd setting of~\cite{Chen2025,HouQinSong2026}. For nonsymmetric data, the time derivative of this moment involves two signed densities, one from each semicircle. Their tail integrals are values of $\Omega$ and agree at the antipode. In Section~\ref{sec:moment} this equality cancels the boundary terms, and positivity of the tails determines the sign of the remaining interaction. Appendix~\ref{sec:appendix} treats the diagonal singularity.

The first two moments of the tails give $q_a$ and $\Q$, hence $q_a^2\le\B\Q/(2\pi^2)$. To estimate $\B$, Section~\ref{sec:pressure} relates the flux of $f$ at its extrema to the pressure $P[u]$. The resulting inequalities are
\begin{equation*}
 D^+\B(t)\le 2\kappa P[u](t,a(t)),\qquad
 q_a'(t)=\tfrac12 q_a(t)^2-P[u](t,a(t)).
\end{equation*}
Adding $2\kappa$ times the second relation to the first eliminates the pressure. Since $\Q(t)\le\Q(0)$, Gr\"onwall's inequality bounds the strain at $a(t)$ on every finite time interval (Section~\ref{sec:globalproof}). Section~\ref{sec:examples} gives nonsymmetric examples with two crossings, with many crossings, and with an interval of zeros.

\section{Nonlocal pressure and the flux potential}\label{sec:pressure}
Let $\omega\in C^\infty(\T)$ be real and mean zero. Choose the velocity $u$ with $u_x=H\omega$ and zero mean. Since $H^2=-I$ on mean-zero functions, the primitive $f=Hu$ and strain $q=H\omega$ satisfy
\begin{equation}\label{eq:primitive-relations}
 \omega=-\Lambda u,\qquad f:=Hu,\qquad f_x=-\omega,\qquad q=-\Lambda f.
\end{equation}
Our Fourier convention is $g(x)=\sum_{n\in\Z}g_n e^{inx}$ with $g_n=(2\pi)^{-1}\int_{\T}g(x)e^{-inx}\,dx$. For real $g$, $g_{-n}=\overline{g_n}$.

\subsection{Pressure and strain}\label{subsec:pressure}

Define the pressure by
\begin{equation}\label{eq:pressure}
 P[u]=-uu_{xx}-H(uHu_{xx}).
\end{equation}
It is invariant under $u\mapsto u+c$, since $H^2u_{xx}=-u_{xx}$. The following identity is the case $p=2$ of Bauer, Kolev, and Preston~\cite[Theorem~17 and Corollary~18]{BauerKolevPreston2016}. We record its Fourier proof to fix the tail weights used in the flux estimate.

\begin{lemma}[Fourier tails of the pressure]\label{lem:pressure}
Let $u\in C^\infty(\T)$ be real-valued with Fourier expansion $u(x)=\sum_{n\in\Z}u_ne^{inx}$. Then for every $x\in\T$,
\begin{equation}\label{eq:pressure-tails}
 P[u](x)=2\sum_{k=1}^{\infty}(2k-1)|T_k(x)|^2,\qquad
 T_k(x):=\sum_{n=k}^{\infty}u_ne^{inx}.
\end{equation}
In particular, $P[u](x)\ge0$ everywhere on $\T$. Moreover, if $u$ is nonconstant, then $P[u](x)>0$ at every point $x\in\T$.
\end{lemma}

\begin{proof}
In the Fourier expansion of $P[u]$, the two terms in~\eqref{eq:pressure} give the multipliers $\ell^2$ and $-\sgn(k+\ell)\sgn(\ell)\ell^2$ on $u_k u_\ell e^{i(k+\ell)x}$. Hence
\begin{equation*}
 P[u](x)=\sum_{k,\ell\in\Z\setminus\{0\}}\ell^2\bigl(1-\sgn(k+\ell)\sgn(\ell)\bigr)u_ku_\ell e^{i(k+\ell)x}.
\end{equation*}
Equal signs give zero. For opposite signs, summing over the two orders gives weight $2\min(|k|,|\ell|)^2$, including when $k+\ell=0$. Thus
\begin{equation*}
 P[u](x)=2\sum_{n,m=1}^{\infty}\min(n,m)^2u_n\overline{u_m}e^{i(n-m)x}.
\end{equation*}
Writing $\min(n,m)^2=\sum_{k=1}^{\min(n,m)}(2k-1)$ and interchanging the order of summation (justified by the rapid decay of $\{u_n\}$) gives \eqref{eq:pressure-tails}.

If $P[u](x_0)=0$, then all $T_k(x_0)$ vanish. Taking successive differences gives $u_ke^{ikx_0}=0$ for $k\ge1$. Reality forces the negative modes to vanish as well.
\end{proof}

Integrating~\eqref{eq:DG} by parts gives
\begin{equation*}
 \frac{d}{dt}\int_{\T}\omega\,dx=2\int_{\T}\omega H\omega\,dx=0,
\end{equation*}
since $H$ is skew-adjoint on $L^2(\T)$. For any real-valued zero-mean profile $\omega$, Cotlar's identity reads
\begin{equation}\label{eq:cotlar}
 H(\omega H\omega)=\frac12\bigl((H\omega)^2-\omega^2\bigr)=\frac12(q^2-\omega^2).
\end{equation}
Applying $H$ to \eqref{eq:DG} and rewriting the transport commutator using $q_x=u_{xx}$ and $\omega_x=-Hu_{xx}$ yields
\begin{equation*}
 uq_x-H(u\omega_x)=uu_{xx}+H(uHu_{xx})=-P[u].
\end{equation*}
Combining this commutator identity with \eqref{eq:cotlar}, we arrive at the Lagrangian strain equation
\begin{equation}\label{eq:strain}
 (\partial_t+u\partial_x)q=\frac12(q^2-\omega^2)-P[u].
\end{equation}

\subsection{A pointwise flux estimate}\label{subsec:fluxbound}

Because $\|q\|_{L^2(\T)}=\|H\omega\|_{L^2(\T)}=\|\omega\|_{L^2(\T)}$, the difference $q^2-\omega^2$ automatically has zero mean on $\T$. Letting $\Lambda^{-1}$ denote the inverse of $\Lambda$ on zero-mean periodic functions, we define the zero-mean \emph{flux potential}
\begin{equation}\label{eq:potential}
 \Pot=\frac12\Lambda^{-1}(q^2-\omega^2).
\end{equation}
The flux potential controls the material derivative of $f$ through the identity $\Pot_x=\omega q$. Its value at the moving minimum must be estimated in terms of the pressure there.

\begin{proposition}[Pointwise pressure control of the flux potential]\label{prop:fluxbound}
For every smooth real-valued zero-mean vorticity $\omega\in C^\infty(\T)$, the flux potential \eqref{eq:potential} satisfies
\begin{equation}\label{eq:fluxbound}
 \partial_x\Pot=\omega q,\qquad |\Pot(x)|\le\kappa P[u](x)\quad\text{for all }x\in\T,
\end{equation}
where
\begin{equation*}
 \kappa=\frac{4\log2-1}{3}.
\end{equation*}
\end{proposition}

\begin{proof}
Since $\partial_x\Lambda^{-1}=-H$ on zero-mean functions and $\int_{\T}\omega q\,dx=0$, Cotlar's identity \eqref{eq:cotlar} gives
\begin{equation*}
 \partial_x\Pot=-\frac12 H(q^2-\omega^2)=-H^2(\omega q)=\omega q.
\end{equation*}
To obtain the Fourier expansion of $\Pot$, observe from $q(x)=\sum_{n\neq0}in u_ne^{inx}$ and $\omega(x)=-\sum_{n\neq0}|n|u_ne^{inx}$ that the complex combination
\begin{equation*}
 q(x)-i\omega(x)=2i\sum_{n=1}^{\infty}nu_ne^{inx}
\end{equation*}
contains only positive frequencies. Its square gives
\begin{equation*}
 q(x)^2-\omega(x)^2=\operatorname{Re}\bigl((q(x)-i\omega(x))^2\bigr)
 =-4\operatorname{Re}\sum_{n,m=1}^{\infty}nm\,u_nu_me^{i(n+m)x}.
\end{equation*}
Applying $\frac12\Lambda^{-1}$, which divides each positive frequency $n+m$ by $n+m$, yields
\begin{equation}\label{eq:Rfourier}
 \Pot(x)=-2\operatorname{Re}
 \sum_{n,m=1}^{\infty}\frac{nm}{n+m}u_nu_me^{i(n+m)x}.
\end{equation}

Set $A_{nm}=nm/(n+m)$ for $n,m\ge1$, extended by $A_{0m}=A_{n0}=0$, and introduce the second-order discrete difference matrix
\begin{equation*}
 B_{nm}=A_{nm}-A_{n-1,m}-A_{n,m-1}+A_{n-1,m-1}\qquad(n,m\ge1).
\end{equation*}
By the fundamental theorem of calculus, $B_{nm}$ admits the positive integral representation and row-sum normalization
\begin{equation}\label{eq:Bmatrix}
 B_{nm}=\int_{n-1}^{n}\int_{m-1}^{m}
\frac{2xy}{(x+y)^3}\,dy\,dx>0,\qquad
 B_{nm}=B_{mn},\qquad \sum_{m=1}^{\infty}B_{nm}=1.
\end{equation}
Indeed, $\sum_{m=1}^{M}B_{nm}=A_{nM}-A_{n-1,M}\to1$. Substitute $u_ne^{inx}=T_n-T_{n+1}$ in~\eqref{eq:Rfourier}. The rapid decay of the tails justifies summation by parts in each index, giving
\begin{equation*}
 \Pot(x)=-2\operatorname{Re}\sum_{n,m=1}^{\infty}B_{nm}T_n(x)T_m(x).
\end{equation*}

Let $d_n=2n-1$ be the pressure weight from \eqref{eq:pressure-tails}. Applying the elementary inequality $2|T_n||T_m|\le (d_n/d_m)|T_n|^2+(d_m/d_n)|T_m|^2$ together with $B_{nm}=B_{mn}>0$, we find
\begin{equation*}
 |\Pot(x)|\le\sum_{n,m=1}^{\infty}2B_{nm}|T_n(x)||T_m(x)|
 \le 2\sum_{n=1}^{\infty}d_n|T_n(x)|^2\left(\sum_{m=1}^{\infty}\frac{B_{nm}}{d_m}\right).
\end{equation*}
It remains to evaluate the supremum over $n\ge1$ of the weighted row sums $\sum_{m\ge1}B_{nm}/(2m-1)$. For $n=1$, we have $B_{1m}=A_{1m}-A_{1,m-1}=\frac{m}{m+1}-\frac{m-1}{m}=\frac{1}{m(m+1)}$. Using the partial-fraction decomposition
\begin{equation*}
 \frac1{m(m+1)(2m-1)}
 =-\frac1m+\frac1{3(m+1)}+\frac4{3(2m-1)},
\end{equation*}
the $n=1$ sum evaluates explicitly to
\begin{equation}\label{eq:kappa}
 \sum_{m=1}^{\infty}\frac{B_{1m}}{2m-1}
 =\sum_{m=1}^{\infty}\frac1{m(m+1)(2m-1)}
 =\frac{4\log2-1}{3}=\kappa,
\end{equation}
using $\sum_{k\ge1}(-1)^{k-1}/k=\log 2$. For $n\ge2$, the entry $B_{n1}=1/[n(n+1)]$ is the only one in the row with denominator $d_m<3$. The row sum in~\eqref{eq:Bmatrix} gives
\begin{equation*}
 \sum_{m=1}^{\infty}\frac{B_{nm}}{2m-1}
 \le B_{n1}+\frac13\sum_{m=2}^{\infty}B_{nm}
 =B_{n1}+\frac13(1-B_{n1})
 =\frac13+\frac{2}{3n(n+1)}
 \le\frac49<\kappa.
\end{equation*}
Comparing with \eqref{eq:pressure-tails} gives $|\Pot(x)|\le\kappa P[u](x)$, completing the proof.
\end{proof}

\subsection{The flux at extrema}\label{subsec:extrema}

The estimate for the oscillation also uses the sign of $\Pot$ at the extrema of $f$.

\begin{proposition}[Positivity of the flux potential at global extrema of $Hu$]\label{prop:extrema}
If $z\in\T$ is either a global minimum or a global maximum of $f=Hu$, then
\begin{equation}\label{eq:extremalpositive}
 \Pot(z)\ge0,
\end{equation}
with strict inequality $\Pot(z)>0$ whenever $f$ is nonconstant.
\end{proposition}

\begin{proof}
Cut the circle at $z$ and consider the shifted increment
\begin{equation*}
 h(x)=f(z+x)-f(z),\qquad x\in(0,2\pi).
\end{equation*}
Because $z$ is a critical point of the smooth $2\pi$-periodic function $f$, Taylor's theorem gives the quadratic endpoint bound
\begin{equation}\label{eq:hendpoint}
 |h(x)|\le C\delta_x^2,\qquad
 \delta_x:=\min\{x,2\pi-x\},\quad x\in(0,2\pi).
\end{equation}
For $n\ge1$, the $n$-th Fourier coefficient of $h$ is $h_n=\frac{1}{2\pi}\int_0^{2\pi}h(x)e^{-inx}\,dx=f_ne^{inz}=-iu_ne^{inz}$, so $h_nh_m=-u_nu_me^{i(n+m)z}$. Writing $(n+m)^{-1}=\int_0^1 r^{n+m-1}\,dr$ in \eqref{eq:Rfourier}, we obtain the radial integral representation
\begin{equation*}
 \Pot(z)=2\operatorname{Re}\int_0^1r
       \left(\sum_{n=1}^{\infty}nh_nr^{n-1}\right)^2dr.
\end{equation*}
For each $r\in[0,1)$, summing the geometric derivative $\sum_{n=1}^\infty nr^{n-1}e^{-inx}=e^{-ix}(1-re^{-ix})^{-2}$ expresses the inner power series as the boundary integral
\begin{equation*}
 \sum_{n=1}^{\infty}nh_nr^{n-1}
 =\frac{1}{2\pi}\int_0^{2\pi}\frac{h(x)e^{-ix}}{(1-re^{-ix})^2}\,dx.
\end{equation*}
Substitution into the radial representation gives
\begin{equation}\label{eq:positivekernel}
 \Pot(z)=\frac1{2\pi^2}\int_0^{2\pi}\int_0^{2\pi}
 h(x)h(y)\,K\!\left(\frac{x-y}{2}\right)\,dx\,dy,
\end{equation}
where the even kernel $K:(-\pi,\pi)\to\R$ is given by
\begin{equation}\label{eq:K}
 K(d)=\frac{\sin d-d\cos d}{4\sin^3d}\quad(0<|d|<\pi),
 \qquad K(0)=\frac1{12}.
\end{equation}

To verify \eqref{eq:positivekernel}--\eqref{eq:K}, observe first that $|1-re^{-ix}|^2=(1-r)^2+4r\sin^2(x/2)\ge c\bigl((1-r)^2+\delta_x^2\bigr)$ for $r\in[0,1]$ and $x\in(0,2\pi)$. Setting $s=1-r$, a direct elementary estimate gives
\begin{equation*}
 \int_0^1
 \frac{r\,dr}{|1-re^{-ix}|^2|1-re^{-iy}|^2}
 \le C\int_0^1\frac{ds}{(s^2+\delta_x^2)(s^2+\delta_y^2)}
 \le \frac{C'}{\delta_x\delta_y(\delta_x+\delta_y)}.
\end{equation*}
Multiplying by $|h(x)h(y)|$ and invoking the quadratic vanishing \eqref{eq:hendpoint} bounds the integrand by $C''\delta_x\delta_y/(\delta_x+\delta_y)\in L^\infty((0,2\pi)^2)$, justifying absolute integrability and Fubini's theorem.

Next, fix $x\neq y$ in $(0,2\pi)$ and put $\zeta=e^{-ix}$, $\eta=e^{-iy}$, and $d=(x-y)/2\in(-\pi,\pi)\setminus\{0\}$. Partial-fraction integration with respect to $r\in(0,1)$ yields
\begin{align}
 \int_0^1\frac{r\zeta\eta}{(1-r\zeta)^2(1-r\eta)^2}\,dr
 ={}&-\frac{\zeta\eta(\zeta+\eta)}{(\zeta-\eta)^3}
       \log\frac{1-\eta}{1-\zeta}\notag\\
 &-\frac{\zeta\eta(2\zeta\eta-\zeta-\eta)}
 {(\zeta-\eta)^2(\zeta-1)(\eta-1)},\label{eq:radialkernel}
\end{align}
where the logarithm is determined continuously along $r\in[0,1]$ from $\log 1=0$. Since $1-e^{-ix}=2i\sin(x/2)e^{-ix/2}$ with $\sin(x/2)>0$ on $(0,2\pi)$, we have $(1-\eta)/(1-\zeta)=\frac{\sin(y/2)}{\sin(x/2)}e^{id}$, so the imaginary part of $\log\frac{1-\eta}{1-\zeta}$ is $d$. On the other hand, writing $\zeta\pm\eta$ in terms of half-angles shows that the rational prefactor $\frac{\zeta\eta(\zeta+\eta)}{(\zeta-\eta)^3}=-\frac{i\cos d}{4\sin^3 d}$ is purely imaginary, while the second rational term in \eqref{eq:radialkernel} has real part $\frac{1}{4\sin^2 d}$. Consequently, the real parts of the two terms on the right-hand side of \eqref{eq:radialkernel} are
\begin{equation*}
 -\frac{d\cos d}{4\sin^3d}\qquad\text{and}\qquad \frac1{4\sin^2d},
\end{equation*}
whose sum is $K(d)$. Taylor expansion gives $K(0)=1/12$, as in~\eqref{eq:K}.

Finally, for $d\in(0,\pi)$, $(\sin d-d\cos d)'=d\sin d>0$, so $\sin d-d\cos d>0$ and hence $K(d)>0$ for all $d\in(-\pi,\pi)$ by evenness. At a global minimum (respectively, global maximum) of $f$, one has $h\ge0$ (respectively, $h\le0$) on $(0,2\pi)$, so $h(x)h(y)\ge0$ everywhere on $(0,2\pi)^2$. Formula \eqref{eq:positivekernel} therefore gives $\Pot(z)\ge0$, with strict inequality whenever $h$ is not identically zero.
\end{proof}

\section{Strain along zero characteristics}\label{sec:zeros}

Write $q_0=H\omega_0$ and $f_0=Hu(0,\cdot)$. The smooth local theory gives a unique solution of~\eqref{eq:DG} on its maximal interval $[0,T_*)$. At a finite maximal time $T=T_*$ the vorticity continuation criterion~\cite[\S2.6]{JiaStewartSverak2019} gives
\begin{equation}\label{eq:BKM}
 \int_0^T\|\omega(t)\|_{L^\infty(\T)}\,dt=\infty.
\end{equation}

We use the flow identities and the energy barrier of Hou, Qin, and Song~\cite[Lemmas~4.5 and~4.6]{HouQinSong2026} at transport coefficient one. We keep the initial label free in order to locate a possible singularity in the absence of symmetry. Let $X(t,\alpha)$ be the flow of $u$, defined by
\begin{equation*}
 \partial_tX(t,\alpha)=u(t,X(t,\alpha)),\qquad X(0,\alpha)=\alpha\in\T,
\end{equation*}
and introduce the Jacobian and its inverse square root,
\begin{equation*}
 J(t,\alpha)=\partial_\alpha X(t,\alpha)>0,\qquad y(t,\alpha)=J(t,\alpha)^{-1/2}>0.
\end{equation*}
From \eqref{eq:DG} and $\partial_xu=q$, the vorticity and flow Jacobian evolve along characteristics according to
\begin{equation}\label{eq:transportflow}
 \begin{gathered}
 \omega(t,X(t,\alpha))=\omega_0(\alpha)J(t,\alpha),\\
 \partial_tJ(t,\alpha)=q(t,X(t,\alpha))J(t,\alpha),
 \qquad \partial_ty(t,\alpha)=-\frac12q(t,X(t,\alpha))y(t,\alpha).
 \end{gathered}
\end{equation}
Thus $X(t,\cdot)$ carries the initial zero set onto the zero set at time $t$. Differentiate $y_t=-q(t,X)y/2$ in time and use~\eqref{eq:strain}. The $q^2y$ terms cancel, giving
\begin{equation}\label{eq:Pinney}
 \partial_{tt}y(t,\alpha)=\frac{\omega_0(\alpha)^2}{4y(t,\alpha)^3}
               +\frac12P[u](t,X(t,\alpha))\,y(t,\alpha)\ge0,
\end{equation}
where nonnegativity follows from Lemma~\ref{lem:pressure}. Thus $t\mapsto y(t,\alpha)$ is convex on $[0,T_*)$ for every label $\alpha\in\T$.

We first record what convexity implies along a zero characteristic.

\begin{lemma}[Trapping of nonpositive strain on zero characteristics]\label{lem:safe}
Let $\omega$ be a smooth mean-zero solution of \eqref{eq:DG} on $[0,T_*)$. If $\alpha\in\T$ satisfies $\omega_0(\alpha)=0$ and $H\omega_0(\alpha)\le0$, then
\begin{equation*}
 q(t,X(t,\alpha))\le0
 \qquad\text{for all }t\in[0,T_*).
\end{equation*}
\end{lemma}

\begin{proof}
For such a label, $y_t(0,\alpha)=-H\omega_0(\alpha)/2\ge0$. Convexity gives $y_t(t,\alpha)\ge0$, so $q(t,X)=-2y_t/y\le0$.
\end{proof}

\begin{lemma}[Localization of finite-time breakdown]\label{lem:breakdown}
Suppose that a nontrivial smooth mean-zero solution of \eqref{eq:DG} has a finite maximal existence time $T\in(0,\infty)$. Then there exists an initial zero $\alpha_*\in\T$ with $\omega_0(\alpha_*)=0$ such that
\begin{equation}\label{eq:dangerlower}
 q(t,X(t,\alpha_*))\ge\frac2{T-t}
 \qquad\text{for every }0\le t<T.
\end{equation}
No assumption on the cardinality, isolation, or vanishing order of the initial zeros is required.
\end{lemma}

\begin{proof}
Fix any label $\alpha\in\T$ with $\omega_0(\alpha)\neq0$. Multiplying \eqref{eq:Pinney} by $2y_t$ shows that the mechanical energy of the singular barrier satisfies
\begin{equation*}
 \frac{d}{dt}\left(y_t(t,\alpha)^2+\frac{\omega_0(\alpha)^2}{4y(t,\alpha)^2}\right)
 =P[u](t,X(t,\alpha))\,y(t,\alpha)y_t(t,\alpha).
\end{equation*}
Convexity implies that $y_t$ is nondecreasing. If $y_t(0,\alpha)\ge0$, then $y(t,\alpha)\ge1$. Otherwise the energy decreases for as long as $y_t\le0$. On this initial interval,
\begin{equation*}
 \frac{\omega_0(\alpha)^2}{4y(t,\alpha)^2}
 \le y_t(t,\alpha)^2+\frac{\omega_0(\alpha)^2}{4y(t,\alpha)^2}
 \le \frac14\bigl(q_0(\alpha)^2+\omega_0(\alpha)^2\bigr).
\end{equation*}
Once $y_t$ becomes nonnegative, $y$ cannot decrease further. Thus at each label with $\omega_0(\alpha)\ne0$,
\begin{equation}\label{eq:nonzerolower}
 y(t,\alpha)^2\ge
 \frac{\omega_0(\alpha)^2}{q_0(\alpha)^2+\omega_0(\alpha)^2}>0
 \qquad\text{for all }t\in[0,T).
\end{equation}

Since $T<\infty$ is the maximal smooth lifespan, the continuation criterion \eqref{eq:BKM} yields times $t_n\uparrow T$ and labels $\alpha_n\in\T$ such that $|\omega(t_n,X(t_n,\alpha_n))|\to\infty$. By \eqref{eq:transportflow}, $J(t_n,\alpha_n)\to\infty$ and thus $y(t_n,\alpha_n)\to0$. Passing to a subsequence by compactness of $\T$, we have $\alpha_n\to\alpha_*$ for some $\alpha_*\in\T$. If $\omega_0(\alpha_*)\neq0$, continuity of $\omega_0$ and $q_0$ would make the lower bound \eqref{eq:nonzerolower} uniformly positive on a neighborhood of $\alpha_*$, contradicting $y(t_n,\alpha_n)\to0$. Therefore $\omega_0(\alpha_*)=0$.

Now fix any $t\in[0,T)$. For all sufficiently large $n$ we have $t<t_n<T$, and convexity of $s\mapsto y(s,\alpha_n)$ on $[0,t_n]$ with $y(0,\alpha_n)=1$ implies
\begin{equation*}
 y(t,\alpha_n)\le\left(1-\frac{t}{t_n}\right)
                     +\frac{t}{t_n}y(t_n,\alpha_n).
\end{equation*}
Letting $n\to\infty$ and using smoothness of the flow in the label variable at the fixed regular time $t<T$, we obtain
\begin{equation*}
 0<y(t,\alpha_*)\le1-\frac{t}{T}
 \qquad\text{for all }t\in[0,T).
\end{equation*}
In particular, $\lim_{s\uparrow T}y(s,\alpha_*)=0$. Applying the supporting-tangent inequality for the convex function $s\mapsto y(s,\alpha_*)$,
\begin{equation*}
 y(s,\alpha_*)\ge y(t,\alpha_*)+y_t(t,\alpha_*)(s-t)\qquad(0\le t<s<T),
\end{equation*}
and letting $s\uparrow T$ gives $y_t/y\le-1/(T-t)$ at $\alpha_*$. Hence $q=-2y_t/y\ge2/(T-t)$ on this characteristic.
\end{proof}

\subsection{The minimum of the primitive}\label{subsec:minimum}

\begin{lemma}[Invariant primitive geometry and cubic degeneracy]\label{lem:minimum}
Let $\omega_0$ satisfy the hypotheses of Theorem~\ref{thm:main}, and let $\omega$ be the maximal smooth solution of \eqref{eq:DG} on $[0,T_*)$ with $a(t)=X(t,a_0)$. For every $t\in[0,T_*)$, the point $a(t)$ is the unique global minimum of $f(t,\cdot)=Hu(t,\cdot)$ on $\T$, and $q_a(t)=H\omega(t,a(t))>0$. Moreover, $a_0$ is an isolated negative crossing of $\omega_0$, and
\begin{equation}\label{eq:orderthree}
 \omega(t,a(t)+x)=O(x^3)\qquad\text{as }x\to0,
\end{equation}
locally uniformly for $t\in[0,T_*)$.
\end{lemma}

\begin{proof}
The singleton condition implies $\omega_0\not\equiv0$. Transport~\eqref{eq:transportflow} and the zero mean then imply that $f(t,\cdot)$ is nonconstant at every regular time. At a minimum $z$, the identity $f_x=-\omega$ gives $\omega(t,z)=0$. The quadratic vanishing of $f(t,y)-f(t,z)$ makes the fractional derivative at $z$ an ordinary integral,
\begin{equation}\label{eq:strictmin}
 \omega(t,z)=0,\qquad
 q(t,z)=-\Lambda f(t,z)=\frac1{4\pi}\int_{\T}
 \frac{f(t,y)-f(t,z)}{\sin^2((z-y)/2)}\,dy>0,
\end{equation}
where strict positivity holds because $f(t,y)\ge f(t,z)$ everywhere and $f(t,\cdot)$ is nonconstant. By \eqref{eq:transportflow}, $z=X(t,\alpha)$ for some initial zero $\alpha$ of $\omega_0$. Every initial zero $\alpha\neq a_0$ satisfies $H\omega_0(\alpha)\le0$ by \eqref{eq:mainhyp}, and therefore $q(t,X(t,\alpha))\le0$ by Lemma~\ref{lem:safe}. Consequently, $z$ must coincide with $a(t)$. Since a continuous periodic function attains at least one global minimum, $a(t)$ is the unique global minimum of $f(t,\cdot)$ on $\T$ and $q_a(t)>0$.

Initially $f_0''(a_0)=-\omega_0'(a_0)=0$. At a smooth minimum this forces $f_0^{(3)}(a_0)=0$, so $\omega_0(a_0+x)=O(x^3)$. On any compact regular time interval the inverse flow has bounded derivative. Thus $X(t,\alpha)=a(t)+x$ implies $\alpha-a_0=O(x)$ in local coordinates. Multiplying $\omega_0(\alpha)$ by the bounded factor $J(t,\alpha)$ in~\eqref{eq:transportflow} proves~\eqref{eq:orderthree}.

Continuity gives $q_0>0$ near $a_0$, so~\eqref{eq:mainhyp} excludes any other zero in that neighborhood. Since $f_0$ has a strict minimum there and no other critical point nearby, $-f_0'$ changes from positive to negative at $a_0$.
\end{proof}

\section{Dissipation of the signed critical moment}\label{sec:moment}

Work on the smooth lifespan $[0,T_*)$ under the hypotheses of Theorem~\ref{thm:main}. In the frame of $a(t)=X(t,a_0)$, set
\begin{equation}\label{eq:moving}
 \begin{gathered}
 w(t,x)=\omega(t,a(t)+x),\qquad
 Q_w(t,x)=Hw(t,x)=q(t,a(t)+x),\\
 U(t,x)=u(t,a(t)+x)-u(t,a(t)).
 \end{gathered}
\end{equation}
Since $\dot a(t)=u(t,a(t))$ and $H$ commutes with spatial translations, \eqref{eq:DG} transforms into the moving-frame system
\begin{equation}\label{eq:movingPDE}
 \partial_tw+U\partial_xw=Q_ww,\qquad \partial_xU=Q_w=Hw,\qquad U(t,0)=0.
\end{equation}
The primitive of $-w$ that vanishes at the moving origin is
\begin{equation}\label{eq:Omega}
 \Omega(t,x)=-\int_0^xw(t,y)\,dy
 =f(t,a(t)+x)-f(t,a(t)).
\end{equation}
By Lemma~\ref{lem:minimum} and the definition $\B(t)=\osc_{\T}(f(t,\cdot))$, $\Omega(t,\cdot)$ is smooth, $2\pi$-periodic, and satisfies
\begin{equation}\label{eq:Omegabounds}
 0\le\Omega(t,x)\le\B(t)\quad\text{for all }x\in\T,\qquad
 \Omega(t,x)=O(x^4)\quad\text{as }x\to0.
\end{equation}

Recall the signed critical moment \eqref{eq:mainQ}, which in the moving frame takes the form
\begin{equation}\label{eq:Qdefinition}
 \Q(t)=-\int_{-\pi}^{\pi}\sgn(x)\,w(t,x)\cot^2\frac{x}{2}\,dx.
\end{equation}
The formula $-w=\Omega_x$ allows us to use $\Omega\ge0$ even when $w$ changes sign on a semicircle. Integrate~\eqref{eq:Qdefinition} by parts on each side of zero. The boundary term vanishes there because $\Omega(x)\cot^2(x/2)=O(x^2)$, and at $\pm\pi$ because the weight vanishes. This gives
\begin{equation}\label{eq:Qpositive}
 \Q(t)=\int_{-\pi}^{\pi}
 \Omega(t,x)\,\Bigl|\cot\frac{x}{2}\Bigr|\csc^2\frac{x}{2}\,dx>0,
\end{equation}
where strict positivity follows because $\Omega(t,\cdot)\ge0$ is nontrivial.

At the antipode, the periodic weight $\Phi(x)=-\sgn(x)\cot^2(x/2)$ and its first derivative vanish, even when $w(t,\pi)\ne0$. Near the origin $U=O(x)$, $w_x=O(x^2)$, and~\eqref{eq:movingPDE} gives $w_t=O(x^3)$ on compact time intervals. These estimates justify differentiation under the integral and integration by parts in the transport term. Thus
\begin{equation}\label{eq:Qprime}
 \Q'(t)=-\int_{-\pi}^{\pi}\sgn(x)\,w(t,x)
 \left[2Q_w(t,x)\cot^2\frac{x}{2}+U(t,x)\frac{d}{dx}\Bigl(\cot^2\frac{x}{2}\Bigr)\right]dx.
\end{equation}

\subsection{The two primitive tails}\label{subsec:tails}

Write $r=\cot(|x|/2)$ on each semicircle and $x(r)=2\arccot r\in(0,\pi)$. At a fixed time define
\begin{equation}\label{eq:densities}
 \rho(r)=-\frac{2w(x(r))}{1+r^2},\qquad
 \ell(r)=\frac{2w(-x(r))}{1+r^2}\qquad(r>0).
\end{equation}
Since $dx/dr=-2/(1+r^2)$ and $x(r)\to0$ as $r\to\infty$, the tails of the two densities are
\begin{equation}\label{eq:tails}
 A_+(r):=\int_r^\infty\rho(s)\,ds=\Omega(x(r)),\qquad
 A_-(r):=\int_r^\infty\ell(s)\,ds=\Omega(-x(r))\qquad(r\ge0).
\end{equation}
By \eqref{eq:Omegabounds} and $2\pi$-periodicity of $\Omega$, these tails enjoy the global bounds and common endpoint value
\begin{equation}\label{eq:tailbounds}
 0\le A_\pm(r)\le\B(t)\quad(r\ge0),\qquad
 A_+(0)=A_-(0)=\Omega(\pi)=:\mu.
\end{equation}
Both densities may change sign, and their common tail value $\mu$ at zero can be smaller than $\B(t)$.

Near the two ends of $(0,\infty)$, smoothness of $w$ across $x=\pm\pi$ ($r=0$) and the cubic vanishing $w(x)=O(x^3)$ at $x=0$ ($r\to\infty$) translate directly into the asymptotic estimates
\begin{align}
 &\rho(r),\,\ell(r)=O(1),\qquad A_\pm(r)=\mu+O(r)
 &&(r\downarrow0),\label{eq:tailorigin}\\
 &\rho(r),\,\ell(r)=O(r^{-5}),\qquad
 A_\pm^{(k)}(r)=O(r^{-4-k}),\quad k=0,1,2
 &&(r\to\infty).\label{eq:tailinfinity}
\end{align}
At the antipode, $\rho(0^+)=-\ell(0^+)=-2w(\pi)$. The change of variables gives $\csc^2(x/2)\,|dx|=2\,dr$. Using~\eqref{eq:Qpositive} and~\eqref{eq:strictmin} at $z=a(t)$, we obtain
\begin{equation}\label{eq:tailmoments}
 \Q(t)=2\int_0^\infty r\bigl(A_+(r)+A_-(r)\bigr)\,dr,\qquad
 q_a(t)=\frac1{2\pi}\int_0^\infty\bigl(A_+(r)+A_-(r)\bigr)\,dr.
\end{equation}

\subsection{The dissipation identity}\label{subsec:dissipation}

Introduce the positive logarithmic difference kernel and the weighted logarithmic tail profiles
\begin{equation*}
 L(v)=\frac{\cosh(v/2)}{4\sinh^2(v/2)}\quad(v\in\R\setminus\{0\}),\qquad
 F_{j,\pm}(\tau)=e^{j\tau/2}A_\pm(e^\tau)\quad(\tau\in\R,\ j\in\{1,3\}).
\end{equation*}
By \eqref{eq:tailorigin}--\eqref{eq:tailinfinity}, $F_{j,\pm}(\tau)$ decays exponentially as $O(e^{j\tau/2})$ when $\tau\to-\infty$ and as $O(e^{(j/2-4)\tau})$ when $\tau\to+\infty$, along with its first derivative. Thus $F_{j,\pm}\in H^1(\R)$.

\begin{proposition}[Exact dissipation of the signed critical moment]\label{prop:dissipation}
Under the hypotheses of Theorem~\ref{thm:main}, at every regular time $t\in[0,T_*)$,
\begin{align}
 \Q'(t)={}&-\frac1{2\pi}
 \sum_{\substack{j\in\{1,3\}\\ \epsilon\in\{+,-\}}}
 \iint_{\R^2}
 \bigl(F_{j,\epsilon}(\tau)-F_{j,\epsilon}(\sigma)\bigr)^2
 L(\tau-\sigma)\,d\tau\,d\sigma\notag\\
 &-\frac1\pi\iint_{(0,\infty)^2}
 A_+(r)A_-(s)\,
 \frac{(r-s)^2+rs(r^2+6rs+s^2)}{(r+s)^3}\,dr\,ds
 \le0.\label{eq:dissipation}
\end{align}
Every integral on the right-hand side of \eqref{eq:dissipation} is an ordinary convergent Lebesgue integral.
\end{proposition}

\begin{proof}
Combine $\rho$ and $\ell$ into a single signed density $\sigma$ on $\R\setminus\{0\}$ via
\begin{equation*}
 \sigma(X)=
 \begin{cases}
 -\rho(X),&X>0,\\
 \ell(-X),&X<0.
 \end{cases}
\end{equation*}
Under the stereographic bijection $X=\cot(x/2)$ from $(-\pi,\pi)\setminus\{0\}$ onto $\R\setminus\{0\}$, the signed measure $w(y)\,dy$ pushes forward to $\sigma(Y)\,dY$, and the zero-mean property of $w$ becomes $\int_{\R}\sigma(Y)\,dY=0$. Using the trigonometric identity $\cot\frac{x-y}{2}=\frac{XY+1}{Y-X}$ for $X=\cot(x/2)$ and $Y=\cot(y/2)$, the moving-frame strain $Q_w=Hw$ takes the form
\begin{equation}\label{eq:cayley-q}
 \widetilde Q(X):=Q_w(2\arctan(1/X))
 =\frac1{2\pi}\pv\int_\R\sigma(Y)\frac{XY+1}{Y-X}\,dY\qquad(X\in\R\setminus\{0\}).
\end{equation}
Similarly, integrating $\partial_xU=Hw$ from $0$ to $x$ gives $U(x)=\frac{1}{\pi}\int_{-\pi}^{\pi}w(y)\log\bigl|\frac{\sin((x-y)/2)}{\sin(y/2)}\bigr|\,dy$. Since
\begin{equation*}
 \log\left|\frac{\sin((x-y)/2)}{\sin(y/2)}\right|
 =\log|X-Y|-\frac12\log(1+X^2)
\end{equation*}
and $\int_{\R}\sigma(Y)\,dY=0$ annihilates the $Y$-independent term $-\frac12\log(1+X^2)$, the relative velocity becomes
\begin{equation}\label{eq:cayley-U}
 \widetilde U(X):=U(2\arctan(1/X))
 =\frac1\pi\int_\R\sigma(Y)\log|X-Y|\,dY\qquad(X\in\R\setminus\{0\}).
\end{equation}

We now rewrite \eqref{eq:Qprime} in terms of $r=|X|>0$. Note that $\frac{d}{dx}(\cot^2(x/2))=-X(1+X^2)$, while $-\sgn(x)w(x)\,dx$ pushes forward to $\rho(r)\,dr$ on $x\in(0,\pi)$ ($X=r>0$) and to $\ell(r)\,dr$ on $x\in(-\pi,0)$ ($X=-r<0$). Thus \eqref{eq:Qprime} reads
\begin{equation*}
 \Q'=\int_0^\infty\rho(r)\bigl[2r^2\widetilde Q(r)-r(1+r^2)\widetilde U(r)\bigr]\,dr
    +\int_0^\infty\ell(r)\bigl[2r^2\widetilde Q(-r)+r(1+r^2)\widetilde U(-r)\bigr]\,dr.
\end{equation*}
Substitute \eqref{eq:cayley-q}--\eqref{eq:cayley-U} and split the $Y$-integrals into $Y=s>0$ (where $\sigma(s)=-\rho(s)$) and $Y=-s<0$ (where $\sigma(-s)=\ell(s)$). In the $(0,\infty)^2$ self-interaction of $\rho$ (and identically of $\ell$), the raw kernel multiplying $\pi^{-1}\rho(r)\rho(s)$ is
\begin{equation*}
 \frac{r^2(1+rs)}{r-s}+(r+r^3)\log|r-s|.
\end{equation*}
To symmetrize the singular term, first truncate to $|r-s|>\varepsilon$. For $b=\rho$ or $b=\ell$, extend $b$ by zero to the real line. The Cauchy terms pair $r^2b$ with the truncated Hilbert transform of $b$, and $r^3b$ with that of $sb(s)$. All four functions lie in $L^2(\R)$ by~\eqref{eq:tailorigin}--\eqref{eq:tailinfinity}, so the symmetric truncations converge in these pairings. Interchanging $r$ and $s$ before taking the limit cancels the pole by $(r^2-s^2)/(r-s)=r+s$. Adding the two interactions between opposite semicircles gives
\begin{align}
 \pi\Q'=\iint_{(0,\infty)^2}
 \Bigl[&\bigl(\rho(r)\rho(s)+\ell(r)\ell(s)\bigr)\mathcal{A}(r,s)
       +2\rho(r)\ell(s)\mathcal{C}(r,s)\Bigr]\,dr\,ds,\label{eq:quadratic}
\end{align}
with kernels
\begin{align}
 \mathcal{A}(r,s)
 &=\frac12\Bigl[(r+s)(1+rs)
 +(r+s+r^3+s^3)\log|r-s|\Bigr],\label{eq:A}\\
 \mathcal{C}(r,s)
 &=\frac12\left[\frac{(r^2+s^2)(rs-1)}{r+s}
 -(r+s+r^3+s^3)\log(r+s)\right].\label{eq:C}
\end{align}
Because the principal-value pole has vanished, the only singularity in \eqref{eq:quadratic} is logarithmic along $r=s$, and the endpoint bounds \eqref{eq:tailorigin}--\eqref{eq:tailinfinity} guarantee absolute convergence of \eqref{eq:quadratic}.

To pass from the sign-indefinite densities $\rho=-A_+'$ and $\ell=-A_-'$ to their nonnegative tails $A_\pm$, observe that the mixed partial derivatives of $\mathcal{A}$ (for $r\neq s$) and $\mathcal{C}$ are
\begin{equation}\label{eq:mixed}
 \begin{split}
 \partial_r\partial_s\mathcal{A}(r,s)
 &=\frac{(r+s)(1+rs)}{2(r-s)^2},\\
 \partial_r\partial_s\mathcal{C}(r,s)
 &=-\frac{(r-s)^2+rs(r^2+6rs+s^2)}{2(r+s)^3},
 \end{split}
\end{equation}
while along the coordinate axis $r=0$, $s>0$, the boundary traces satisfy the exact cancellation
\begin{equation*}
 \mathcal{A}(0,s)=-\mathcal{C}(0,s)=\tfrac12\bigl(s+(s+s^3)\log s\bigr).
\end{equation*}
The matching values $A_+(0)=A_-(0)=\mu$ therefore cancel the axis terms. Lemma~\ref{lem:tail-ibp} justifies the two integrations by parts, including the corners and the diagonal, and gives
\begin{equation*}
 \pi\Q'=\sum_{j\in\{1,3\}}\bigl(E_j[A_+]+E_j[A_-]\bigr)
 -\iint_{(0,\infty)^2} A_+(r)A_-(s)\,
 \frac{(r-s)^2+rs(r^2+6rs+s^2)}{(r+s)^3}\,dr\,ds,
\end{equation*}
where $E_j$ is the finite part in Lemma~\ref{lem:fp-half-line}. Its logarithmic representation gives~\eqref{eq:dissipation}. The difference squares and the cross term are nonnegative before their minus signs because $L>0$ and $A_\pm\ge0$.
\end{proof}

\begin{remark}[The antipodal endpoint]\label{rem:cut}
The two tails agree at $r=0$ by periodicity of $f$. This is the only boundary condition at the antipode used in Lemma~\ref{lem:tail-ibp}. In particular the vorticity at $a(t)+\pi$ may be nonzero.
\end{remark}

\section{Proof of global regularity}\label{sec:globalproof}

We compare the first two moments of the tails and then use the strain equation to control the growth of the primitive.

\begin{lemma}[Sharp interpolation of the strain]\label{lem:strainosc}
Under the hypotheses of Theorem~\ref{thm:main}, at every regular time $t\in[0,T_*)$,
\begin{equation}\label{eq:strainosc}
 q_a(t)^2\le\frac{\B(t)\Q(t)}{2\pi^2}.
\end{equation}
\end{lemma}

\begin{proof}
Set $h(r)=A_+(r)+A_-(r)$ for $r\ge0$. By \eqref{eq:tailbounds}, $0\le h(r)\le 2\B(t)$ for all $r\ge0$. Writing the square of the $L^1(0,\infty)$ integral over the ordered simplex $\{0<s<r<\infty\}$ gives
\begin{equation*}
 \left(\int_0^\infty h(r)\,dr\right)^2
 =2\int_0^\infty h(r)\left(\int_0^r h(s)\,ds\right)dr
 \le 4\B(t)\int_0^\infty rh(r)\,dr
 =2\B(t)\Q(t).
\end{equation*}
Using the second identity in~\eqref{eq:tailmoments} gives~\eqref{eq:strainosc}. To see that the constant is sharp even for smooth two-crossing data, take the even primitive $\Omega_n(x)=(1+\cot^{2n}(x/2))^{-1}$ for integers $n\ge2$, extended by $\Omega_n(0)=0$. Its negative derivative has exactly two crossings and is degenerate at zero. Both tails equal $(1+r^{2n})^{-1}$. As $n\to\infty$ they converge to $\mathbf{1}_{(0,1)}$ in $L^1((0,\infty),(1+r)\,dr)$ by dominated convergence. The limiting tails give equality.
\end{proof}

\begin{lemma}[Growth of the primitive oscillation]\label{lem:oscillation}
Under the hypotheses of Theorem~\ref{thm:main}, the oscillation $\B(t)$ is locally Lipschitz on $[0,T_*)$ and its upper right Dini derivative $D^+\B(t):=\limsup_{h\downarrow0}h^{-1}(\B(t+h)-\B(t))$ satisfies
\begin{equation}\label{eq:oscillation}
 D^+\B(t)\le 2\kappa P[u](t,a(t))
 \qquad\text{for all }t\in[0,T_*),
\end{equation}
where $\kappa=(4\log2-1)/3$ is the constant from Proposition~\ref{prop:fluxbound}.
\end{lemma}

\begin{proof}
Since $\Omega_x=-w$, $U_x=Q_w$, and $w_t+Uw_x=Q_ww$, we have
\begin{equation*}
 \partial_x(\partial_t\Omega+U\partial_x\Omega)
 =-2Q_ww=-2\partial_x\Pot(t,a(t)+x).
\end{equation*}
Both $\Omega(t,0)$ and $U(t,0)$ vanish. Integration from $0$ to $x$ gives
\begin{equation}\label{eq:primitivePDE}
 \partial_t\Omega(t,x)+U(t,x)\partial_x\Omega(t,x)
 =2\bigl(\Pot(t,a(t))-\Pot(t,a(t)+x)\bigr).
\end{equation}

We have $\B(t)=\max_x\Omega(t,x)$. Smoothness of $\Omega$ on each compact regular time interval gives local Lipschitz continuity of $\B$. For $h_n\downarrow0$ realizing $D^+\B(t)$, take maximizers $x_n$ at time $t+h_n$. After passage to a subsequence, $x_n\to x_*$, a maximizer at time $t$. The difference quotient for $\B$ is bounded above by that for $\Omega(\cdot,x_n)$, whose limit is $\partial_t\Omega(t,x_*)$. Hence
\begin{equation*}
 D^+\B(t)\le
 \max_{x\in\Argmax\Omega(t,\cdot)}\partial_t\Omega(t,x).
\end{equation*}
At every maximizer $x\in\Argmax\Omega(t,\cdot)$, one has $\partial_x\Omega(t,x)=0$, and $z:=a(t)+x$ is a global maximum of $f(t,\cdot)=Hu(t,\cdot)$ on $\T$. Proposition~\ref{prop:extrema} therefore gives $\Pot(t,a(t)+x)\ge0$. Evaluating \eqref{eq:primitivePDE} at $x$ and applying Proposition~\ref{prop:fluxbound} at $a(t)$ yields
\begin{equation*}
 \partial_t\Omega(t,x)=2\bigl(\Pot(t,a(t))-\Pot(t,a(t)+x)\bigr)
 \le 2\Pot(t,a(t))
 \le 2\kappa P[u](t,a(t)),
\end{equation*}
proving \eqref{eq:oscillation}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Let $\omega\in C^\infty([0,T_*)\times\T)$ be the maximal smooth solution of \eqref{eq:DG} with initial datum $\omega_0$. By Lemma~\ref{lem:minimum}, $a(t)=X(t,a_0)$ remains the unique global minimum of $Hu(t,\cdot)$ with $q_a(t)>0$ and $\omega(t,a(t)+x)=O(x^3)$ on $[0,T_*)$. Proposition~\ref{prop:dissipation} and \eqref{eq:Qpositive} therefore imply
\begin{equation*}
 0<\Q(t)\le\Q_0\qquad\text{for all }t\in[0,T_*).
\end{equation*}

Evaluating the Lagrangian strain equation \eqref{eq:strain} along $\dot a(t)=u(t,a(t))$, where $\omega(t,a(t))=0$, gives
\begin{equation}\label{eq:qariccati}
 q_a'(t)=\frac12q_a(t)^2-P[u](t,a(t)).
\end{equation}
Set $Z=\B+2\kappa q_a$. Since $q_a>0$, $Z\ge\B$. The pressure terms in~\eqref{eq:oscillation} and~\eqref{eq:qariccati} cancel, and~\eqref{eq:strainosc} gives
\begin{align*}
 D^+Z(t)=D^+\B(t)+2\kappa q_a'(t)
 &\le 2\kappa P[u](t,a(t))+\kappa q_a(t)^2-2\kappa P[u](t,a(t))\\
 &=\kappa q_a(t)^2
 \le\frac{\kappa\Q(t)}{2\pi^2}\B(t)
 \le\frac{\kappa\Q_0}{2\pi^2}Z(t)
 =\lambda Z(t).
\end{align*}
Since $Z$ is locally Lipschitz on $[0,T_*)$, it is differentiable almost everywhere with $Z'(t)=D^+Z(t)\le\lambda Z(t)$, so Gr\"onwall's inequality gives
\begin{equation*}
 Z(t)\le Z_0e^{\lambda t}\qquad\text{for all }t\in[0,T_*).
\end{equation*}
Using $\B(t)\le Z(t)$ together with Lemma~\ref{lem:strainosc} yields $q_a(t)^2\le (2\pi^2)^{-1}\Q_0Z_0e^{\lambda t}$, establishing all bounds in \eqref{eq:mainbounds} on $[0,T_*)$.

Suppose toward a contradiction that $T_*<\infty$. Lemma~\ref{lem:breakdown} furnishes an initial zero $\alpha_*\in\T$ of $\omega_0$ along whose trajectory $q(t,X(t,\alpha_*))\ge 2/(T_*-t)$ for all $t\in[0,T_*)$. Every initial zero $\alpha\neq a_0$ has $H\omega_0(\alpha)\le0$ by \eqref{eq:mainhyp}, and hence $q(t,X(t,\alpha))\le0$ on $[0,T_*)$ by Lemma~\ref{lem:safe}. Necessarily $\alpha_*=a_0$, so $q_a(t)\ge 2/(T_*-t)\to\infty$ as $t\uparrow T_*$, contradicting the finite-time upper bound $q_a(t)^2\le (2\pi^2)^{-1}\Q_0Z_0e^{\lambda T_*}$. Thus $T_*=\infty$, and uniqueness holds by the local theory.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:two}]
Lift the circle so that the negative crossing $a_0$ and the positive crossing $b_0$ satisfy $a_0<b_0<a_0+2\pi$. On $(a_0,b_0)$ we have $\omega_0<0$ and hence $f_0'=-\omega_0>0$, while on $(b_0,a_0+2\pi)$ we have $\omega_0>0$ and hence $f_0'<0$. Thus $f_0=Hu_0$ is strictly increasing on $[a_0,b_0]$ and strictly decreasing on $[b_0,a_0+2\pi]$, attaining a unique global minimum at $a_0$ and a unique global maximum at $b_0$. Applying the strict fractional extremum identity \eqref{eq:strictmin} to $f_0$ at $a_0$ and to $-f_0$ at $b_0$ yields $H\omega_0(a_0)>0$ and $H\omega_0(b_0)<0$. Consequently $\Zp(\omega_0)=\{a_0\}$, and since $\omega_0'(a_0)=0$ by assumption, Theorem~\ref{thm:main} yields global smoothness. Finally, transport of the two sign-definite arcs preserves the unimodal profile of $Hu(t,\cdot)$ for all $t\ge0$, giving $\B(t)=Hu(t,X(t,b_0))-Hu(t,a(t))=\int_{a(t)}^{X(t,b_0)}(-\omega(t,x))\,dx=\frac12\|\omega(t)\|_{L^1(\T)}$ and confirming \eqref{eq:two-mass}.
\end{proof}

\section{Nonsymmetric examples}\label{sec:examples}

\subsection{Two non-antipodal crossings}\label{subsec:explicit}

For $c\in(-1/3,1/3)$, consider the trigonometric polynomial of degree at most three given by
\begin{equation}\label{eq:wc}
 w_c(x)=(1-\cos x)\,\bigl[c(1-\cos x)-\sin x\bigr]\,(1+3c\sin x).
\end{equation}
Direct differentiation verifies that $w_c=-\Omega_c'$ for the smooth $2\pi$-periodic primitive
\begin{equation}\label{eq:Omegac}
 \Omega_c(x)=(1-\cos x)^2
 \left[\frac12+c\sin x-c^2(1-\cos x)\right],
\end{equation}
so $w_c$ automatically has zero mean. Because $|c|<1/3$, the last factor $1+3c\sin x>0$ never vanishes. Rewriting $c(1-\cos x)-\sin x=2\sin(x/2)\bigl(c\sin(x/2)-\cos(x/2)\bigr)$ shows that the zero set of $w_c$ on $\T$ consists of the two points
\begin{equation*}
 a_0=0,\qquad b_0=2\arccot c\in(0,2\pi).
\end{equation*}
Near zero, $w_c(x)=-x^3/2+O(x^4)$, and $b_0$ is a simple positive crossing. For $c\neq0$ the two zeros are not antipodal. Since an odd periodic function vanishes at both fixed points of its reflection, $w_c$ cannot be odd about any point when $c\ne0$.

All constants in Theorem~\ref{thm:main} can be evaluated in closed form for $\omega_0=w_c$. Expanding \eqref{eq:wc} into Fourier modes gives
\begin{align}
 w_c(x)={}&c\left(-\frac54\cos x+2\cos2x-\frac34\cos3x\right)\notag\\
 &+\left(-1+\frac{15c^2}{4}\right)\sin x
 +\left(\frac12-3c^2\right)\sin2x
 +\frac{3c^2}{4}\sin3x.\label{eq:wcfourier}
\end{align}
Apply $H\sin(nx)=-\cos(nx)$ and $H\cos(nx)=\sin(nx)$ to evaluate $q_a(0)$. The maximum of $\Omega_c$ is at $b_0$, where $(\cos b_0,\sin b_0)=(c^2-1,2c)/(1+c^2)$. Only the odd part of $w_c$ contributes to $\Q_0$. Substituting $v=\cos x$ on the positive semicircle gives $\Q_0=2\int_{-1}^1[(1+v)-3c^2(1-v^2)]\,dv$. Thus
\begin{equation}\label{eq:wcconstants}
 q_a(0)=\frac{1-3c^2}{2},\qquad
 \B(0)=\frac{2}{(1+c^2)^2},\qquad
 \Q_0=4-8c^2.
\end{equation}
By Corollary~\ref{cor:two} and Theorem~\ref{thm:main}, every initial datum $\omega_0=Aw_c$ ($A>0$, $|c|<1/3$) generates a global smooth solution. For $A=1$, \eqref{eq:mainbounds} gives the explicit global bound
\begin{equation}\label{eq:wcbound}
 \B(t)+2\kappa q_a(t)
 \le\left[\frac{2}{(1+c^2)^2}+\kappa(1-3c^2)\right]
       \exp\left(\frac{\kappa(4-8c^2)}{2\pi^2}t\right)
 \qquad(t\ge0).
\end{equation}

\subsection{Multiple sign changes}\label{subsec:multiple}

For an even integer $N\ge100$, let $f_N=Fp_N$ and $\omega_{0,N}=-f_N'$, where
\begin{equation}\label{eq:many}
 F(x)=(1-\cos x)^2,\qquad
 p_N(x)=1+\frac8{N^2}\left(\cos Nx+\tfrac1{10}\sin Nx\right).
\end{equation}
Because $N\ge100$, $p_N(x)\ge 1-8\sqrt{1.01}/N^2>0$ everywhere on $\T$. Thus $f_N(x)\ge0$ vanishes exclusively at $a_0=0$ to fourth order, so $\omega_{0,N}$ has zero mean and a degenerate cubic negative crossing at $0$.

Let $q_{0,N}=H\omega_{0,N}=-\Lambda f_N$. Expanding the base profile $F(x)=\frac32-2\cos x+\frac12\cos 2x$ gives $-\Lambda F(x)=2\cos x-\cos 2x$, and the positive frequencies of $F(p_N-1)$ lie between $N-2$ and $N+2$. Summing the moduli of its Fourier coefficients after multiplying by $|k|$ bounds the cosine modulation by $32/N$ and the sine modulation by $3.2/N$ in $L^\infty(\T)$. At $x=0$, the sine modes of $-\Lambda(F(p_N-1))$ vanish and the cosine modes cancel identically because
\begin{equation*}
 \frac32N-(N+1)-(N-1)+\frac14(N+2)+\frac14(N-2)=0.
\end{equation*}
Consequently,
\begin{equation}\label{eq:manyq}
 q_{0,N}(0)=1,\qquad
 \bigl\|q_{0,N}-(2\cos x-\cos2x)\bigr\|_{L^\infty(\T)}
 \le\frac{35.2}{N}.
\end{equation}

Now let $x\in\T\setminus\{0\}$ be any other zero of $\omega_{0,N}$. Using $F'(x)=2\sin x(1-\cos x)=2\cot(x/2)F(x)$, the condition $f_N'(x)=0$ becomes $2\cot(x/2)p_N(x)+p_N'(x)=0$. Since $|p_N'(x)|\le 8\sqrt{1.01}/N$ by Cauchy--Schwarz, the following bound places all these roots near $\pi$,
\begin{equation}\label{eq:manylocation}
 \Bigl|\cot\frac{x}{2}\Bigr|
 =\frac{|p_N'(x)|}{2p_N(x)}
 \le\frac{4\sqrt{1.01}}
 {N(1-8\sqrt{1.01}/N^2)}<\frac{4.1}{N}.
\end{equation}
Writing $r=\cot(x/2)$, we have the rational identity
\begin{equation*}
 2\cos x-\cos2x
 =-3+\frac{12r^2+4r^4}{(1+r^2)^2}.
\end{equation*}
Combining \eqref{eq:manyq} and \eqref{eq:manylocation} for $N\ge100$ yields $q_{0,N}(x)<-2.6<0$ at every zero $x\neq0$ of $\omega_{0,N}$. Therefore $\Zp(\omega_{0,N})=\{0\}$ and $\omega_{0,N}'(0)=0$, so Theorem~\ref{thm:main} guarantees global smooth regularity.

To count the sign changes near $\pi$, set $x=\pi+s/N$. Since $N$ is even, $Nx=N\pi+s\equiv s\pmod{2\pi}$, and direct evaluation gives
\begin{align}
 \frac{Nf_N'(\pi+s/N)}{F(\pi+s/N)}
 ={}&-2N\tan\frac{s}{2N}
 \left[1+\frac8{N^2}\left(\cos s+\frac1{10}\sin s\right)\right]\notag\\
 &+8\left(-\sin s+\frac1{10}\cos s\right).\label{eq:manysigns}
\end{align}
For $|s|\le2\pi$ the right-hand side differs from $-s+8(-\sin s+\tfrac1{10}\cos s)$ by less than $0.008$. Indeed, with $z=s/(2N)$ and $\theta=\pi/100$, the inequalities $|\tan z-z|\le |z|^3\sec^2\theta/3$ and $|\tan z|\le |z|\sec\theta$ bound the error by $(2\pi^3\sec^2\theta/3+16\pi\sqrt{1.01}\sec\theta)/N^2$. At the points
\begin{equation*}
 s=-2\pi,\ -\frac{3\pi}{2},\ -\pi,\ \pi,\ \frac{3\pi}{2},\ 2\pi,
\end{equation*}
the comparison expression has signs $+,-,+,-,+,-$ and modulus greater than $2$. The same signs hold for $f_N'(\pi+s/N)$. Since $f_N'$ is analytic, the five intervening intervals contain five distinct sign changes, in addition to the cubic crossing at zero. If $-f_N'$ were odd about some point, then $f_N$ would be invariant under the corresponding reflection. That reflection would fix its unique minimum at zero, but $f_N(-x)\ne f_N(x)$ because of the $\sin Nx$ term.

There is no upper bound on the number of crossings in this construction. Replace $8$ in $p_N$ by $A>0$. For fixed $A$, every nonzero critical point satisfies $|\cot(x/2)|=O(A/N)$, and~\eqref{eq:manyq} holds with error $O(A/N)$. Hence their strain is negative for all sufficiently large even $N$. For each fixed $s$, the left-hand side of~\eqref{eq:manysigns} now tends to $-s+A(-\sin s+\tfrac1{10}\cos s)$. Given $m$, take $A>(m+1)\pi$. At $s_j=(j+\tfrac12)\pi$, $0\le j\le m$, these limits alternate in sign. The analytic derivative $f_N'$ therefore has at least $m$ sign changes near $\pi$ for sufficiently large even $N$.

\subsection{An interval of zeros}\label{subsec:plateau}

Fix a closed interval $I=[\theta_1,\theta_2]\subset(0,2\pi)$ of positive length. Choose a smooth periodic function $f$ with the following properties.
\begin{enumerate}[label=(\roman*),leftmargin=2.2em]
 \item $f$ attains its unique global minimum at $a_0=0$, with $f(x)-f(0)=cx^4+O(x^5)$ ($c>0$) near $x=0$;
 \item $f'(x)>0$ strictly for $x\in(0,\theta_1)$ and $f'(x)<0$ strictly for $x\in(\theta_2,2\pi)$, with independent asymmetric profiles on the two transitional arcs;
 \item $f(x)=M:=\max_{\T}f$ is constant across the plateau $x\in[\theta_1,\theta_2]$.
\end{enumerate}
For instance, prescribe $f'(x)=4cx^3$ near zero in a local coordinate, taper the positive and negative branches smoothly to zero to infinite order at the respective ends of $I$, and set $f'=0$ on $I$. A bump of the appropriate sign in the interior of the branch with smaller absolute integral equalizes the two integrals. The primitive is then periodic, and the branches can be chosen asymmetric.

Define $\omega_0=-f'\in C^\infty(\T)$. Then $\int_{\T}\omega_0\,dx=0$, and the zero set of $\omega_0$ is precisely $\{0\}\cup[\theta_1,\theta_2]$. At $a_0=0$ we have $\omega_0'(0)=-f''(0)=0$ and $H\omega_0(0)=-\Lambda f(0)>0$ by \eqref{eq:strictmin}. Conversely, every point $z\in[\theta_1,\theta_2]$ is a global maximum of the nonconstant function $f$, so applying \eqref{eq:strictmin} to $-f$ yields
\begin{equation*}
 H\omega_0(z)=-\Lambda f(z)=-\frac{1}{4\pi}\int_{\T}\frac{M-f(y)}{\sin^2((z-y)/2)}\,dy<0
 \qquad\text{for all }z\in[\theta_1,\theta_2].
\end{equation*}
Hence $\Zp(\omega_0)=\{0\}$, and Theorem~\ref{thm:main} establishes global smooth regularity for $\omega_0$.

\section{Limits of the criterion}\label{sec:scope}

At a simple negative crossing, $\omega_0'(a_0)<0$ and the relative primitive begins with $\tfrac12|\omega_0'(a_0)|x^2$. The integrand of~\eqref{eq:Qpositive} is then asymptotic to $4|\omega_0'(a_0)|/|x|$. Thus the moment used here diverges logarithmically for this class of data.

When several initial zeros have positive strain, Lemma~\ref{lem:breakdown} still gives a fixed zero characteristic satisfying~\eqref{eq:dangerlower} if breakdown occurs in finite time. Lemma~\ref{lem:safe} restricts its initial label to $\Zp(\omega_0)$. The global minimum, however, can no longer be identified from these facts with one prescribed characteristic throughout the lifespan. For nonzero mean $\bar\omega$, the primitive satisfies $f_x=-(\omega-\bar\omega)$, and the right-hand side of Cotlar's identity~\eqref{eq:cotlar} acquires the additional term $\bar\omega^2/2$. Both the zero-set argument and the strain equation use the mean-zero hypothesis.

The bounds in~\eqref{eq:mainbounds} concern the primitive oscillation and the strain at $a(t)$. The long-time behavior of higher Sobolev norms for these data remains a separate question.

\appendix

\section{Finite parts and boundary terms}\label{sec:appendix}

The first lemma identifies the finite part of the diagonal kernel in logarithmic coordinates. The second treats the boundary terms at the common endpoint of the two tails. We use an additive symmetric cutoff in $r-s$ throughout.

\begin{lemma}[Half-line finite-part Dirichlet identity]\label{lem:fp-half-line}
Let $a\in C^2([0,\infty))$ be real-valued and suppose that
\begin{equation*}
 a^{(k)}(r)=O(r^{-4-k})\qquad\text{as }r\to\infty,\quad k=0,1,2.
\end{equation*}
For $j\in\{1,3\}$, put
\begin{equation*}
 m_j(r,s)=\frac{(rs)^{(j-1)/2}(r+s)}2,\qquad
 F_j(\tau)=e^{j\tau/2}a(e^\tau)\quad(\tau\in\R),
\end{equation*}
and define the truncated functional
\begin{equation*}
 E_{j,\varepsilon}[a]
 =\iint_{\substack{r,s>0\\ |r-s|>\varepsilon}}
       \frac{m_j(r,s)\,a(r)a(s)}{(r-s)^2}\,dr\,ds
  -\frac2\varepsilon\int_0^\infty r^j a(r)^2\,dr\qquad(\varepsilon>0).
\end{equation*}
Then $F_j\in H^1(\R)$, the limit $E_j[a]:=\lim_{\varepsilon\downarrow0}E_{j,\varepsilon}[a]$ exists in $\R$, and
\begin{equation}\label{eq:fp-identity}
 E_j[a]
 =-\frac12\iint_{\R^2}
        \bigl(F_j(\tau)-F_j(\sigma)\bigr)^2L(\tau-\sigma)\,d\tau\,d\sigma,
 \qquad
 L(v)=\frac{\cosh(v/2)}{4\sinh^2(v/2)}.
\end{equation}
In particular, $E_j[a]\le0$.
\end{lemma}

\begin{proof}
Since $a\in C^2([0,\infty))$ satisfies $a(r)=O(1)$ near $r=0$ and $a^{(k)}(r)=O(r^{-4-k})$ as $r\to\infty$, we have $F_j(\tau)=O(e^{j\tau/2})$ as $\tau\to-\infty$ and $F_j(\tau)=O(e^{(j/2-4)\tau})$ as $\tau\to+\infty$, with identical exponential decay bounds for $F_j'(\tau)$. Hence $F_j\in H^1(\R)$.

Set $G(r)=r^{j/2}a(r)=F_j(\log r)$ for $r>0$. Writing $v=\log(r/s)$, the hyperbolic identities $\frac{r+s}{2\sqrt{rs}}=\cosh(v/2)$ and $\frac{(r-s)^2}{rs}=4\sinh^2(v/2)$ show that, off the diagonal $r=s$,
\begin{equation*}
 \frac{m_j(r,s)\,a(r)a(s)}{(r-s)^2}\,dr\,ds
 =G(r)G(s)\,L\!\left(\log\frac{r}{s}\right)\frac{dr\,ds}{rs}.
\end{equation*}
For fixed $r>0$ and $\varepsilon>0$, the truncated $s$-integral against $L(\log(r/s))\,s^{-1}ds$ can be evaluated in closed form. Setting $s=rz$ and $\delta=\varepsilon/r$, the integrand becomes
\begin{equation*}
 \frac{1+z}{2\sqrt z(1-z)^2}
 =\frac{d}{dz}\left(\frac{\sqrt z}{1-z}\right),
\end{equation*}
so integrating over $\{z>0 : |1-z|>\delta\}$ yields
\begin{equation}\label{eq:fp-row}
 R_\varepsilon(r)
 :=\int_{\substack{s>0\\|r-s|>\varepsilon}}
       L\!\left(\log\frac{r}{s}\right)\frac{ds}{s}
 =
 \begin{cases}
 \displaystyle
 \frac{\sqrt{1-\delta}+\sqrt{1+\delta}}{\delta},
       &0<\delta<1,\\[8pt]
 \displaystyle\frac{\sqrt{1+\delta}}{\delta},&\delta\ge1.
 \end{cases}
\end{equation}
Comparing \eqref{eq:fp-row} with the counterterm $2r/\varepsilon=2/\delta$ via Taylor expansion of $\sqrt{1\pm\delta}$ for $0<\delta<1$, and bounding $\delta^{-1}|\sqrt{1+\delta}-2|\le C\delta^{-1/2}$ for $\delta\ge1$, we obtain an absolute constant $C>0$ such that
\begin{equation*}
 \left|R_\varepsilon(r)-\frac{2r}{\varepsilon}\right|
 \le
 \begin{cases}
 C\varepsilon/r,&r>\varepsilon,\\
 C(r/\varepsilon)^{1/2},&0<r\le\varepsilon.
 \end{cases}
\end{equation*}

Using symmetry of the region $\{r,s>0 : |r-s|>\varepsilon\}$ together with $2G(r)G(s)=G(r)^2+G(s)^2-(G(r)-G(s))^2$, we decompose $E_{j,\varepsilon}[a]$ exactly as
\begin{equation*}
\begin{aligned}
 E_{j,\varepsilon}[a]
 ={}&
 -\frac12\iint_{\substack{r,s>0\\|r-s|>\varepsilon}}
      \bigl(G(r)-G(s)\bigr)^2L\!\left(\log\frac{r}{s}\right)\frac{dr\,ds}{rs}\\
 &+\int_0^\infty G(r)^2
       \left(R_\varepsilon(r)-\frac{2r}{\varepsilon}\right)
       \frac{dr}{r}.
\end{aligned}
\end{equation*}
The remainder integral on the second line is bounded in modulus by
\begin{equation}\label{eq:fp-error}
 C\varepsilon\int_\varepsilon^\infty r^{j-2}a(r)^2\,dr
 +C\varepsilon^{-1/2}\int_0^\varepsilon r^{j-1/2}a(r)^2\,dr,
\end{equation}
which is $O(\varepsilon|\log\varepsilon|)$ for $j=1$ and $O(\varepsilon)$ for $j=3$, hence vanishes as $\varepsilon\downarrow0$.

Meanwhile, the nonnegative integrand in the first term increases monotonically as $\varepsilon\downarrow0$ to the full difference-square integral over $(0,\infty)^2$. Changing variables via $r=e^\tau$ and $s=e^\sigma$ transforms this limit into the right-hand side of \eqref{eq:fp-identity}. Notice that the latter integral is finite because $L(v)=v^{-2}+O(1)$ as $v\to0$, $L(v)=O(e^{-|v|/2})$ as $|v|\to\infty$, and $F_j\in H^1(\R)$ satisfies
\begin{equation*}
 \int_{\R}|F_j(\tau+v)-F_j(\tau)|^2\,d\tau
 \le \min\bigl\{v^2\|F_j'\|_{L^2(\R)}^2,\,4\|F_j\|_{L^2(\R)}^2\bigr\}.
\end{equation*}
Monotone convergence now gives~\eqref{eq:fp-identity}.
\end{proof}

\begin{lemma}[Joint integration by parts for tails with equal endpoint values]\label{lem:tail-ibp}
Let $a,b\in C^2([0,\infty))$ satisfy the decay hypotheses of Lemma~\ref{lem:fp-half-line}, and assume that $a(0)=b(0)=\mu$. Set $\rho=-a'$ and $\ell=-b'$, and decompose the kernels \eqref{eq:A}--\eqref{eq:C} as $\mathcal{A}=\mathcal{A}_1+\mathcal{A}_3$ and $\mathcal{C}=\mathcal{C}_1+\mathcal{C}_3$, where
\begin{equation*}
\begin{aligned}
 \mathcal{A}_1(r,s)&=\tfrac12(r+s)(1+\log|r-s|),\\
 \mathcal{A}_3(r,s)&=\tfrac12\bigl[rs(r+s)+(r^3+s^3)\log|r-s|\bigr],\\
 \mathcal{C}_1(r,s)&=-\tfrac12\left[\frac{r^2+s^2}{r+s}+(r+s)\log(r+s)\right],\\
 \mathcal{C}_3(r,s)&=\tfrac12\left[\frac{rs(r^2+s^2)}{r+s}-(r^3+s^3)\log(r+s)\right].
\end{aligned}
\end{equation*}
Then
\begin{equation}\label{eq:joint-ibp}
\begin{aligned}
 &\iint_{(0,\infty)^2}
       \Bigl[\bigl(\rho(r)\rho(s)+\ell(r)\ell(s)\bigr)\mathcal{A}(r,s)
                 +2\rho(r)\ell(s)\mathcal{C}(r,s)\Bigr]\,dr\,ds\\
 &\quad =
 \sum_{j\in\{1,3\}}\bigl(E_j[a]+E_j[b]\bigr)
 -\iint_{(0,\infty)^2}
       a(r)b(s)\,
       \frac{(r-s)^2+rs(r^2+6rs+s^2)}{(r+s)^3}\,dr\,ds.
\end{aligned}
\end{equation}
Aside from the finite-part functionals $E_j[a]$ and $E_j[b]$ defined in Lemma~\ref{lem:fp-half-line}, all integrals in \eqref{eq:joint-ibp} are absolutely convergent Lebesgue integrals. In particular, if $a,b\ge0$ on $[0,\infty)$, then the right-hand side of \eqref{eq:joint-ibp} is nonpositive.
\end{lemma}

\begin{proof}
To handle both the diagonal singularity along $r=s$ and the corner singularity of $\mathcal{C}_1$ at $(r,s)=(0,0)$ without ambiguity, introduce for $\eta>0$ the smooth logarithmic regularization
\begin{equation*}
 \lambda_\eta(z)=\frac12\log(z^2+\eta^2)\qquad(z\in\R),
\end{equation*}
and define $\mathcal{A}_{j,\eta},\mathcal{C}_{j,\eta}$ ($j\in\{1,3\}$) by replacing $\log|r-s|$ with $\lambda_\eta(r-s)$ in $\mathcal{A}_j$ and $\log(r+s)$ with $\lambda_\eta(r+s)$ in $\mathcal{C}_j$. Since $\lambda_\eta$ is even and finite at $z=0$, every regularized kernel extends continuously to $[0,\infty)^2$ and satisfies, for each fixed $\eta>0$ and $j\in\{1,3\}$,
\begin{equation}\label{eq:ibp-axis}
 \mathcal{A}_{j,\eta}(0,s)+\mathcal{C}_{j,\eta}(0,s)=0\quad(s\ge0),
 \qquad \mathcal{A}_{j,\eta}(0,0)=\mathcal{C}_{j,\eta}(0,0)=0.
\end{equation}

Fix $\eta>0$ and $j\in\{1,3\}$. We integrate by parts twice on the truncated square $(h,R)^2$ ($0<h<R<\infty$) and then send $h\downarrow0$ and $R\uparrow\infty$. Because the logarithms are smoothly regularized, the rational parts of $\mathcal{C}_{1,\eta}$ and $\mathcal{C}_{3,\eta}$ have mixed second derivatives bounded near the corner by $O((r+s)^{-1})$ and $O(r+s)$ respectively (both locally integrable on $[0,1]^2$), and $a,b$ decay rapidly at infinity, passing to the quadrant $(0,\infty)^2$ is legitimate. For any symmetric kernel $\mathcal{K}$ satisfying these bounds, integrating $\int_0^\infty\int_0^\infty a'(r)a'(s)\mathcal{K}(r,s)\,dr\,ds$ twice by parts produces the boundary contribution
\begin{equation*}
 \mu^2\mathcal{K}(0,0)+2\mu\int_0^\infty a(s)\,\partial_s\mathcal{K}(0,s)\,ds,
\end{equation*}
together with the interior term $\iint_{(0,\infty)^2}a(r)a(s)\,\partial_r\partial_s\mathcal{K}(r,s)\,dr\,ds$. Summing the two self-interactions for $a$ and $b$ with the symmetric cross-interaction $2a'(r)b'(s)\mathcal{C}_{j,\eta}(r,s)$ and using $a(0)=b(0)=\mu$, the total boundary contribution at fixed $\eta>0$ equals
\begin{equation*}
 2\mu^2\bigl(\mathcal{A}_{j,\eta}(0,0)+\mathcal{C}_{j,\eta}(0,0)\bigr)
 +2\mu\int_0^\infty\bigl(a(s)+b(s)\bigr)\,
       \partial_s\bigl(\mathcal{A}_{j,\eta}(0,s)+\mathcal{C}_{j,\eta}(0,s)\bigr)\,ds,
\end{equation*}
which vanishes identically by \eqref{eq:ibp-axis} before taking $\eta\downarrow0$.

It remains to pass to the limit $\eta\downarrow0$ in the interior integrals. First, on the left-hand side of \eqref{eq:joint-ibp}, $|\lambda_\eta(r\mp s)|\le |\log|r\mp s||+C$ for $0<\eta\le1$, and $\rho,\ell$ are bounded with $O(r^{-5})$ decay, so dominated convergence sends the regularized density integrals to the left-hand side of \eqref{eq:joint-ibp}.

Next, for the self-interaction mixed derivatives, set $d=r-s$ and
\begin{equation*}
 K_\eta(d)=\frac{d^2-\eta^2}{(d^2+\eta^2)^2}
       =-\frac{d}{dd}\left(\frac d{d^2+\eta^2}\right).
\end{equation*}
Direct differentiation gives $\partial_r\partial_s\mathcal{A}_{1,\eta}(r,s)=m_1(r,s)K_\eta(r-s)$ and
\begin{equation}\label{eq:ibp-regularized}
 \partial_r\partial_s\mathcal{A}_{3,\eta}(r,s)
 =m_3(r,s)K_\eta(r-s)
  +(r+s)\frac{\eta^4}{\bigl((r-s)^2+\eta^2\bigr)^2}.
\end{equation}
When multiplied by $a(r)a(s)$ (or $b(r)b(s)$) and integrated over $(0,\infty)^2$, the second term in \eqref{eq:ibp-regularized} is $O(\eta)$ (since $\int_{\R}\eta^4(d^2+\eta^2)^{-2}\,dd=\frac{\pi}{2}\eta$) and hence vanishes as $\eta\downarrow0$. To evaluate the limit of the principal $K_\eta$ term, change to symmetric and difference coordinates $x=(r+s)/2$, $d=r-s$, and define
\begin{equation*}
 g_j(d)=\int_{|d|/2}^\infty
       a\!\left(x+\frac{d}{2}\right)a\!\left(x-\frac{d}{2}\right)
       m_j\!\left(x+\frac{d}{2},x-\frac{d}{2}\right)dx\qquad(d\in\R).
\end{equation*}
The function $g_j$ is even and $g_j(0)=\int_0^\infty r^j a(r)^2\,dr$. To see that $g_j$ is bounded, take $d\ge0$ and write $r=s+d$. On $r\ge s$, $m_1(r,s)\le r$ and $m_3(r,s)\le r^2s$. The decay of $a$ bounds the integrals uniformly in $d$. For $|d|\le1$, the integrand in the $x$ coordinate is even in $d$. Its second $d$-derivative on $x\ge |d|/2$ is bounded by a constant on $x\le2$ and by $C(1+x)^{j-10}$ on $x\ge2$. Taylor's formula thus gives an integrated error $O(d^2)$. The omitted part of $g_j(0)$ from $0<x<|d|/2$ is $O(|d|^{j+1})$, so $g_j(d)-g_j(0)=O(d^2)$. As $\int_{\R}K_\eta=0$ and $|K_\eta(d)|\le d^{-2}$, dominated convergence gives
\begin{equation*}
\begin{aligned}
 \lim_{\eta\downarrow0}\iint_{(0,\infty)^2}a(r)a(s)m_j(r,s)K_\eta(r-s)\,dr\,ds
 &=\lim_{\eta\downarrow0}\int_{\R}\bigl(g_j(d)-g_j(0)\bigr)K_\eta(d)\,dd\\
 &=\int_{\R}\frac{g_j(d)-g_j(0)}{d^2}\,dd\\
 &=\lim_{\varepsilon\downarrow0}
      \left[
       \int_{|d|>\varepsilon}\frac{g_j(d)}{d^2}\,dd
       -\frac{2g_j(0)}{\varepsilon}
      \right]
 =E_j[a],
\end{aligned}
\end{equation*}
and analogously for $b$.

Finally, on $(0,\infty)^2$ the mixed derivatives $\partial_r\partial_s\mathcal{C}_{1,\eta}$ and $\partial_r\partial_s\mathcal{C}_{3,\eta}$ converge pointwise as $\eta\downarrow0$ to
\begin{equation*}
 \partial_r\partial_s\mathcal{C}_1(r,s)
 =-\frac{(r-s)^2}{2(r+s)^3},\qquad
 \partial_r\partial_s\mathcal{C}_3(r,s)
 =-\frac{rs(r^2+6rs+s^2)}{2(r+s)^3},
\end{equation*}
and are dominated uniformly in $\eta\in(0,1]$ by $C(r+s)^{-1}$ and $C(r+s)$, respectively. Since both majorants are integrable against $|a(r)b(s)|$ on $(0,\infty)^2$, dominated convergence applies to the cross-interaction terms as well. Letting $\eta\downarrow0$ establishes \eqref{eq:joint-ibp}, and combining \eqref{eq:joint-ibp} with Lemma~\ref{lem:fp-half-line} yields nonpositivity when $a,b\ge0$.
\end{proof}

\printbibliography

\end{document}